\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  american,
]{article}
\usepackage{xcolor}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{color}
\usepackage{fancyvrb}

\DefineVerbatimEnvironment{Highlighting}{Verbatim}{commandchars=\\\{\}}
\newenvironment{Shaded}{}{}

\newcommand{\NormalTok}[1]{#1}

\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
\usepackage[bidi=basic,shorthands=off]{babel}
\else
\usepackage[bidi=default,shorthands=off]{babel}
\fi
\ifLuaTeX
  \usepackage{selnolig} % disable illegal ligatures
\fi
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={The covering number C(36{,} 8{,} 2) is 27},
  pdfauthor={Tom Ball · Frontier Research Laboratory},
  pdflang={en-US},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The covering number C(36, 8, 2) is 27}
\author{Tom Ball · Frontier Research Laboratory}
\date{Preprint · Version 1 · 27 November 2026}

\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\begin{document}
\maketitle

\textbf{Abstract.} We prove that the minimum number of eight-element
subsets of a 36-element set needed to cover every pair is 27. The upper
bound uses the known construction stored in the La Jolla Coverings
Repository. For the lower bound, we rule out a 26-block covering,
including coverings that allow repeated blocks. The proof combines
structural reductions with finite case checks, including clausal
refutations and capacity-cut certificates checked in Lean. A clean Lean
4.33.1 build checked both the general and distinct-block versions of the
exact minimum. We also give a short counting argument excluding 25
blocks, independently of the certificate-based exclusion of 26.


\section{1. The problem and the
result}\label{the-problem-and-the-result}

For a finite set of \(v\) points, a \((v,k,t)\) covering is a family of
\(k\)-element subsets, called blocks, with every \(t\)-element subset
contained in a block. Write \(C(v,k,t)\) for the minimum size of such a
family.

\textbf{Theorem 1.} \(C(36,8,2)=27\). The lower bound holds even if
blocks are counted with multiplicity, and the upper bound is attained by
27 distinct blocks.

The historical archive records bounds \(25\le C(36,8,2)\le27\) {[}1{]}.
Theorem 3.1(A) of Todorov {[}2{]} applies with \((v-1)/(k-1)=5\) and
gives \(5^2+5-2\cdot5\cdot4/8=25\). Horsley {[}3, Theorem 14(a){]} also
gives 25 for these parameters. The pair-covering table in Gordon,
Patashnik and Kuperberg {[}4{]} stops at 32 points. Todorov's separate
1986 table {[}5{]} has not been inspected for this manuscript. We make
no claim of historical priority.

The main task is to prove that there is no cover with exactly 26 blocks.
If a smaller cover existed, adding blocks would yield a 26-block cover
without losing pair coverage. This padding argument is applied only in
the setting that allows repeated blocks. Excluding that larger class
also excludes smaller covers with distinct blocks.

\section{2. The known upper bound}\label{the-known-upper-bound}

Let the point set be \(\{0,\ldots,17\}\times\{0,1\}\). Take a 27-block
covering of the pairs of the 18 first coordinates by four-element
blocks. Replace each seed block \(S\) by \(S\times\{0,1\}\). Points with
distinct first coordinates occur together because the seed covers that
pair of coordinates. Points with the same first coordinate occur
together in any lifted block through that coordinate. Distinct seed
blocks lift to distinct blocks. The seed used here is listed in Appendix
A; the seed number \(C(18,4,2)=27\) is covered by Mills {[}6{]} and the
handbook account {[}7{]}. Optimality of the seed is not needed for the
lift and does not imply optimality of the lift.

The La Jolla archive records a 27-block contribution by Michael Dambmann
dated 25 November 2008. Its surviving design, dated 21 January 2009, is
the doubled covering used here {[}1{]}. We neither identify Dambmann's
original block list with these stored blocks nor attribute the specific
seed rows to Mills. In \texttt{Witness36.lean}, the covering check
verifies the actual doubled rows, including their size and coverage of
all 630 unordered pairs. The final distinct-block theorem checks the
ordinary simple-covering formulation as well.

\section{3. An elementary lower bound of
26}\label{an-elementary-lower-bound-of-26}

\textbf{Proposition 2.} No 25 blocks cover all pairs of a 36-element
set.

\textbf{Proof.} Every point lies in at least five blocks, because each
occurrence meets at most seven of the other 35 points. There are 200
point-block incidences. The excess over five occurrences per point is
20, so at least 16 points have degree exactly five. Call this set \(D\),
with \(d=|D|\). Each member of \(D\) meets every other point exactly
once: its five blocks have exactly 35 places for other points.

For a block \(B\), choose \(x\in D\setminus B\). Assign each member of
\(B\) to the unique block through \(x\) containing that member. Any
member of \(B\cap D\) must have its assigned block to itself among the
members of \(B\); sharing would repeat a pair already in \(B\). Thus at
most five members of \(B\) lie in \(D\), and five is impossible because
the other three members would have no assigned block. If
\(|B\cap D|=4\), the other four members all lie in the remaining block
through \(x\).

Writing \(a_B=|B\cap D|\) and counting ordered pairs in \(D\) gives

\[
d(d-1)=\sum_B a_B(a_B-1)\le 3\sum_B a_B=15d.
\]

Since \(d\ge16\), equality holds. Thus \(d=16\), each block has zero or
four points in \(D\), and every point outside \(D\) has degree six.
There are 20 mixed blocks and five blocks disjoint from \(D\).

Fix a mixed block and let \(S\) be its four-point part outside \(D\).
For each member of \(D\) outside this block, the assignment argument
produces a mixed block containing that point and \(S\). No member of
\(D\) can be in two such blocks, since its pairs with the elements of
\(S\) occur once. The mixed blocks with the same \(S\) therefore
partition \(D\) in groups of four and there are exactly four of them.
The 20 mixed blocks give five such sets \(S\). They are pairwise
disjoint: a point shared by two would have degree at least eight.
Consequently \(160=190-5\cdot6\) pairs cross between these sets, and
only the five \(D\)-free blocks can cover them. Those blocks cover at
most \(5\cdot28=140\) pairs. This is impossible. \(\square\)

Padding rules out all smaller covers. A separate Lean formalization of
this argument uses \texttt{Covering36.no\_cover\_25\_elementary}; it is
not a dependency of the exact-value proof below.

\section{4. The exclusion of 26
blocks}\label{the-exclusion-of-26-blocks}

\subsection{4.1 Incidence reductions}\label{incidence-reductions}

Represent a hypothetical 26-block covering by a Boolean \(26\times36\)
incidence matrix \(M\), with blocks as rows. Write \(d(p)\) for the
column sum at point \(p\). Again \(d(p)\ge5\), and \(d(p)=5\) implies
every pair involving \(p\) occurs exactly once. Call the degree-five
points \emph{low}, and let \(L\) be their number. The row sums give
\(\sum_p d(p)=208\), so

\[
\sum_{p:\,d(p)\ge6}(d(p)-6)=L-8.
\]

In particular \(L\ge8\). The exact pair-incidence constraints for low
points impose further conditions on their support pattern and on the
possible degrees and supports of other points. The structural reduction
\texttt{Cover.remaining\_low\_counts} bounds \(L\) by 13 and excludes
\(L=10,11,12,13\). The proof uses the actual incidence structure in each
exclusion, rather than assuming a census of the full Boolean matrices.

For \(L=8\), all other points have degree six. A checked four-low-row
obstruction first rules out a row containing four low points. The
remaining low-incidence patterns reduce, by relabeling, to the three
profiles called Rep1, Rep4 and Rep5. For \(L=9\), exactly one point has
degree seven and all other non-low points have degree six. Each low
point sees one of two row profiles. Let \(q\) count the low points
incident with exactly one row containing a single low point. The row
census gives \(q\in\{0,3,6,9\}\); separate arithmetic and support
arguments rule out \(3,6,9\). At \(q=0\), any cover produces an instance
of one of two residual templates, indexed 0 and 18.

\subsection{4.2 The six finite
obligations}\label{the-six-finite-obligations}

The proof assembles the following obligations using Lean theorems that
preserve the relevant hypotheses under normalization and connect a
hypothetical covering to the checked residual instance. The rep and
orbit labels name cases, not conjectural classifications.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Obligation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Finite closure and source entry point
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Eight low points, four-low row & A shared CNF encoding and 19 checked
refutations; \texttt{FourLowSharedComplete}. \\
Rep1 & 13 frozen signature cases; \texttt{Rep1Complete}. \\
Rep4 & Two frozen signature cases; \texttt{Rep4FullClose}. \\
Rep5 & 15 frozen signature cases; \texttt{Rep5FullClose}. \\
Orbit 0 & Contained: 63 representatives. Middle: 13 LRAT refutations and
a direct count for 04\_05. Disjoint: 11 representatives with a further
checked split in the repeated-edge case. The contained and disjoint
cases use checked capacity-cut trees; \texttt{Orbit0Assembly}. \\
Orbit 18 & Coverage by relative placements of three A groups, capacity
reduction to 44 layouts, and a load check on all nine B columns for each
surviving layout; \texttt{Orbit18CapacityComplete}. \\
\end{longtable}
}

In the Orbit 0 split one classifies the overlap of two fixed anchor
supports: a two-element support is contained in, meets in one element,
or is disjoint from a three-element support. Case normalization fixes
the required anchors. For example, the contained branch keeps the
grouping of four distinguished columns as two pairs. It takes orbit
representatives under allowed row relabelings and exchange of the two
pairs, retaining repeated supports. The proof establishes that the
operations preserve the residual conditions of the actual matrix, then
transports the 63 contradictions back through the normalization.

For Orbit 18 the three A groups are normalized jointly, not
independently. The first group is put into one of ten shapes. The second
group is normalized in its stabilizer, while the third group stays on
the same rows. This gives \(5{,}504\) first/second placements and
\(7{,}420\) possibilities for the third, or \(40{,}839{,}680\) candidate
triples before pruning. A surviving matrix would give nine B supports in
the computed domains. A row already full from the A groups cannot occur
in such a support; remaining row slots must also accommodate the forced
B contributions. The soundness of these necessary conditions is proved
in Lean. The subsequent checks cover all nine B columns for all 44
surviving layouts, yielding the contradiction.

\subsection{4.3 Why the computations imply the
theorem}\label{why-the-computations-imply-the-theorem}

For a clausal refutation, the formal bridge gives the implication in the
direction needed: a valid matrix in the case induces a satisfying
Boolean assignment for the checked encoding. The LRAT proof format
{[}8{]} supplies a checkable derivation of contradiction from the
clauses; a solver's UNSAT report is not a premise. Clause generation and
mapping from the original matrix model are part of the formal check. For
capacity-cut trees, the checker proves that splits cover the remaining
possibilities and that each excluded branch violates a necessary row or
support condition. The case generators and external searches need not be
trusted for these conclusions. The joins discharge all six obligations,
then the padding argument and witness give Theorem 1.

\section{5. Formal statement and
verification}\label{formal-statement-and-verification}

The final Lean module is \texttt{Exact36Release.lean}. The statements
have no residual hypotheses; in the statements below, \(n\) ranges over
natural numbers.

\begin{Shaded}
\begin{Highlighting}[]
\NormalTok{Covering36.covering36\_minimum :}
\NormalTok{  Covering36.CoverExists 27 ∧}
\NormalTok{    ∀ n, Covering36.CoverExists n → 27 ≤ n}

\NormalTok{Covering36.covering36\_simple\_minimum :}
\NormalTok{  Covering36.Simple.SimpleCoverExists 27 ∧}
\NormalTok{    ∀ n, Covering36.Simple.SimpleCoverExists n → 27 ≤ n}
\end{Highlighting}
\end{Shaded}

The predicate in \texttt{Core36.lean} requires exactly eight entries per
row and a shared row for every two distinct points. It permits repeated
rows. The simple theorem expresses the distinct-block result. A fresh
source build checked the full 2,146-module build plan on Lean 4.33.1
{[}9{]}, commit \texttt{819816b2e0a3bf405af45ae5c7af2491d8f5bee6}. The
run completed on 27 November 2026 in an initially empty work directory.
Compilation took approximately 3 h 15 min after staging. The final type
and axiom audit found exactly \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound} for each theorem,
with no \texttt{sorryAx} or native decision axiom in either dependency
chain.

\textbf{Artifact status.} The clean build used the full pinned local
sources and proof inputs, with a source manifest and successful build
receipt. This manuscript is an account of that formal proof, not a
self-contained replacement for the Lean artifact. A complete portable
source-and-certificate package has not yet been independently rebuilt by
an outside reviewer. A separate standalone
\texttt{leanchecker\ -\/-fresh} replay was not run. Public distribution
should pair this paper with the pinned sources, proof inputs, build
instructions, hashes and verification receipt.

\textbf{AI contribution disclosure.} Tom Ball directed the project and
chose to pursue the impossibility of 26 blocks rather than search for
another upper-bound construction. AI systems contributed substantively:
ChatGPT/Atlas developed and formalized reductions, checked the archived
witness, and assembled the final proof; Claude contributed to the formal
A5 and Orbit 18 arguments and audited interfaces; Gemini contributed to
certificate reconstruction and the clean-build tooling; and GrokBot
contributed the 25-block argument and prior-art and witness-provenance
checks. The substantive claims above are supported by the mathematical
arguments and Lean checks. These checks and AI-assisted audits are
separate from independent human peer review.

\section{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  D. M. Gordon, \emph{La Jolla Coverings Repository}, version 1.2.1
  (2026),
  \href{https://doi.org/10.5281/zenodo.24119701}{doi:10.5281/zenodo.24119701};
  covering record \((36,8,2)\) and its contribution history. Dataset
  distributed under CC BY 4.0.
\item
  D. T. Todorov, ``Lower bounds for coverings of pairs by large
  blocks,'' \emph{Combinatorica} \textbf{9} (1989), 217--225,
  \href{https://doi.org/10.1007/BF02124682}{doi:10.1007/BF02124682}.
\item
  D. Horsley, ``Generalising Fisher's inequality to coverings and
  packings,'' \emph{Combinatorica} \textbf{37} (2017), 673--696,
  \href{https://doi.org/10.1007/s00493-016-3326-9}{doi:10.1007/s00493-016-3326-9}.
\item
  D. M. Gordon, O. Patashnik and G. Kuperberg, ``New constructions for
  covering designs,'' \emph{J. Combin. Des.} \textbf{3} (1995),
  269--284,
  \href{https://doi.org/10.1002/jcd.3180030404}{doi:10.1002/jcd.3180030404}.
\item
  D. T. Todorov, ``A table for the coverings of pairs,'' in
  \emph{Mathematics and Education in Mathematics}, Proceedings of the
  15th Spring Conference, Sofia, Bulgarian Academy of Sciences (1986),
  pp.~472--481. Bibliographic citation; primary text not inspected.
\item
  W. H. Mills, ``On the covering of pairs by quadruples I,'' \emph{J.
  Combin. Theory Ser. A} \textbf{13} (1972), 55--78,
  \href{https://doi.org/10.1016/0097-3165\%2872\%2990008-8}{doi:10.1016/0097-3165(72)90008-8}.
\item
  D. M. Gordon and D. R. Stinson, ``Coverings,'' in C. J. Colbourn and
  J. H. Dinitz (eds.), \emph{Handbook of Combinatorial Designs}, 2nd
  ed., CRC Press (2007), pp.~365--373,
  \href{https://dmgordon.org/papers/hcd.pdf}{authors' copy}.
\item
  L. Cruz-Filipe, M. J. H. Heule, W. A. Hunt Jr., M. Kaufmann and P.
  Schneider-Kamp, ``Efficient certified RAT verification,'' \emph{CADE
  26}, LNCS \textbf{10395}, Springer (2017), 220--236,
  \href{https://doi.org/10.1007/978-3-319-63046-5_14}{doi:10.1007/978-3-319-63046-5\_14}.
\item
  L. de Moura and S. Ullrich, ``The Lean 4 theorem prover and
  programming language,'' \emph{CADE 28}, LNCS \textbf{12699}, Springer
  (2021), 625--635,
  \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.
\end{enumerate}

\section{Appendix A. The 18-point
seed}\label{appendix-a.-the-18-point-seed}

The following rows are obtained by collapsing the twin point pairs in
the archived 36-point design {[}1{]}, with labels converted to 0--17. To
recover the witness in the file \texttt{Witness36.lean}, add to each
line a copy of the same four numbers increased by 18.

\begin{Shaded}
\begin{Highlighting}[]
\NormalTok{ 0  1  2  3}
\NormalTok{ 0  1  4  5}
\NormalTok{ 0  6 13 15}
\NormalTok{ 0  7 10 17}
\NormalTok{ 0  8 12 16}
\NormalTok{ 0  9 11 14}
\NormalTok{ 1  6 11 16}
\NormalTok{ 1  7 12 14}
\NormalTok{ 1  8 10 15}
\NormalTok{ 1  9 13 17}
\NormalTok{ 2  3  8  9}
\NormalTok{ 2  4 10 11}
\NormalTok{ 2  5 14 15}
\NormalTok{ 2  6 12 17}
\NormalTok{ 2  7 13 16}
\NormalTok{ 3  4 16 17}
\NormalTok{ 3  5 12 13}
\NormalTok{ 3  6 10 14}
\NormalTok{ 3  7 11 15}
\NormalTok{ 4  5  6  7}
\NormalTok{ 4  8 13 14}
\NormalTok{ 4  9 12 15}
\NormalTok{ 5  8 11 17}
\NormalTok{ 5  9 10 16}
\NormalTok{ 6  7  8  9}
\NormalTok{10 11 12 13}
\NormalTok{14 15 16 17}
\end{Highlighting}
\end{Shaded}

\end{document}